\documentclass[12pt]{article}
\usepackage{mathrsfs,amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Deciding the order of an endpoint variation for polynomial integrators},
  pdfauthor={Zhenyu Sun},pdfsubject={Endpoint variations, semialgebraic paths and finite words}}
\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\Span}{span}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\title{Deciding the order of an endpoint variation\\for polynomial integrators}
\author{Zhenyu Sun}
\date{December 14, 2026}

\begin{document}
\maketitle

\begin{abstract}
Consider $\dot x=u$, $\dot y=P(x)$, where $P$ is polynomial and $P(0)=0$. For a prescribed nonzero vector, we determine the orders at which it can occur as the first nonzero Taylor coefficient of the endpoint. The controls are uniformly bounded and act in a terminal interval of length $O(\lambda)$. The endpoint must depend smoothly on the initial state, the terminal time and $\lambda$. The set of orders is either empty or cofinite, with a computable threshold depending only on the dimensions and the degree bound. For real algebraic data we give an algorithm that computes the minimum, taking it to be infinite for the empty set. The proof uses a finite quadrature that accounts for travel between its nodes. The key estimate holds for every positive continuous semialgebraic density on a closed ball. Each rectifiable path admits a semialgebraic replacement of uniformly bounded complexity with the same endpoints and at most a constant multiple of its weighted length.

For finite words of constant controls with smooth durations and amplitudes, minimization over all word lengths is undecidable. We construct a family in fixed dimension with two nonnegative vertical velocities of degree at most eight. The least order for a smooth endpoint is always seven, whereas the least word order is seven or nine. If the encoded computation halts after $\ell$ steps, the shortest word attaining order seven has exactly $6\ell+2$ segments. Undecidability persists for a single polynomial map with three outputs when only the target varies.
\end{abstract}

\tableofcontents

\section{Which endpoint orders are attainable?}\label{sec:intro}
Starting at the origin, consider
\[
 \dot a=u,\qquad \dot b=v,\qquad \dot y_1=a^8,\qquad \dot y_2=a^6 b^2 .
\]
No nonzero point on the positive $y_2$-axis is attainable, since $y_1=0$ forces $a$ to vanish throughout. Yet a short excursion gives an endpoint tangent to that axis. On each of two consecutive intervals of length $\lambda$, take simultaneous triangular excursions of heights $\lambda^{3/2}$ in $a$ and $\lambda$ in $b$, reversing the sign of the $a$-excursion on the second interval. The two vertical increments have orders thirteen and twelve. A fixed dilation of time puts the controls in any prescribed neighborhood of zero. Translation of the initial state introduces odd powers of the transverse excursion, but these cancel in the pair. The complete endpoint is polynomial in $\lambda$. For a general polynomial drift we ask which orders can occur and how one can decide whether any such order exists.

\subsection{Endpoint variations and attainable orders}
Fix $t_0<t$ and $0<\varepsilon<t-t_0$. For a family of uniformly bounded, piecewise smooth controls, let $X(\tau,\lambda,\zeta)$ denote the state at time $\tau$ starting at $\zeta$ at time $t_0$. The control may depend on $\tau$ and $\lambda$ and is independent of $\zeta$. For each $(\tau,\lambda)$ the closure of the control range lies in the admissible set. We require a smooth extension of $X$ to a neighborhood of $[t-\varepsilon,t]\times\{0\}\times\{0\}$. At $\zeta=0$ we require the expansion $\lambda^s q(\tau)+O(\lambda^{s+1})$ uniformly in the indicated terminal times, with target $q(t)\ne0$. We write $\mathscr K_t$ for the resulting cone when the window below is allowed to have an arbitrary positive exponent. We include zero separately. In Knobloch's definition the control agrees with the reference control before $\tau-\lambda^\kappa$ for some $\kappa>0$~\cite[pp.~1376--1377, Definition~2.1]{Kn83}. To compare orders we prescribe the smaller class with a window of length at most $L\lambda$ for some fixed $L$. All constructions below give a constant leading coefficient in terminal time. In necessity arguments we fix $\tau=t$.

Consider the polynomial integrator
\begin{equation}\label{eq:general-integrator}
 \dot x=u,\qquad \dot y=P(x),\qquad
 x\in\R^n,\quad y\in\R^r,\qquad P(0)=0,\quad \deg P\le M .
\end{equation}
Here $n,r,M\ge1$ are integers, the reference state and control are zero, and the control set contains a neighborhood of zero. No rank or sign assumption is imposed on $P$. For $(p,z)\ne0$ let $\mathcal S(P,p,z)$ consist of the integers $s\ge1$ for which a bounded control family acting in a terminal window of length $O(\lambda)$ has a jointly smooth endpoint and, from the origin, gives
\[
 (x_{\rm end},y_{\rm end})=\lambda^s(p,z)+O(\lambda^{s+1}).
\]
The number of smooth pieces of a control may depend on $\lambda$. Throughout, a condition is \emph{effectively semialgebraic} if an algorithm produces a real first-order formula for the condition, treating the coefficients and target as free real variables. Real quantifier elimination then decides the condition on rational or real algebraic data~\cite{BCR98}.

\begin{theorem}[Decidability and a uniform threshold]\label{th:decision}
Fix $n,r,M$ and let $(p,z)\ne0$.
\begin{enumerate}
\item For each specified $s$, membership in $\mathcal S(P,p,z)$ is effectively semialgebraic. At any attainable order the endpoint can be chosen polynomial in the initial state, the terminal time and $\lambda$.
\item Membership of $(p,z)$ in Knobloch's cone is effectively semialgebraic. It is equivalent to $\mathcal S(P,p,z)\ne\varnothing$.
\item There is a computable $B=B(n,r,M)\ge2$ such that every nonempty $\mathcal S(P,p,z)$ has minimum at most $B$ and contains every integer $s\ge B^2$. Thus finitely many tests determine the whole set, including whether it is empty.
\end{enumerate}
\end{theorem}

Corollary~\ref{cor:any-point} treats variations for which only the expansion at the origin is prescribed. The algorithm relies on full actuation in $x$ and independence of the vertical velocity from $y$. Its use of quantifier elimination to construct a family of paths gives no practical complexity estimate.

\subsection{Related work and proof strategy}
The distinction between a family of attainable points and a smooth variation of a flow matters for high-order controllability. Kawski defines tangent vectors by a pointwise asymptotic condition~\cite{Ka90}. Bianchini and Kawski study how the available variations depend on the order and show that their addition can fail~\cite{BK03}. Bianchini and Stefani construct summable variations under hypotheses on vector fields along a trajectory~\cite{BS93}. Aguilar and Lewis use compositions of flows and homogeneous approximations to obtain controllability criteria~\cite{AL12}. Here the horizontal motion is fully actuated. Translation of the initial state turns joint endpoint smoothness into simultaneous regularity of finitely many polynomial moments of that motion.

Two issues arise when one replaces a trajectory by an atomic measure. First, ordinary quadrature matches the moments but omits the time needed to travel to its nodes. We control that time with a density determined by the measure itself. Second, even when this density is semialgebraic, its integral along a path can contain logarithms. We use the geometry of Lipschitz cells~\cite[\S3.1.3]{Valette} to obtain a bounded family of paths, then exploit positivity to remove logarithms from the existence test. This argument does not require the distance function to be semialgebraic. The bound on the order uses quantitative curve selection~\cite{BR22}.

A different decision problem arises if one restricts the controls to finite words. Theorem~\ref{th:counter-words} encodes the computation graph of a fixed register machine into the zero set of one vertical velocity. A curved path realizes the target direction in every instance. On the normalized slice $a=1$, each affine segment in the zero set encodes at most one transition. Corollary~\ref{cor:machine-length} recovers the computation time from the minimum number of segments. In Corollary~\ref{cor:fixed-word-map} only the target varies, and the set of targets attainable at order seven by smooth finite words is not semialgebraic.

\section{Travel to the nodes of a quadrature}\label{sec:quad}
\subsection{Matching moments with bounded travel costs}
Fix a duration $T>0$ and write $\mu$ for the occupation measure of a path $x$ on $[0,T]$. Put $\mathcal V=\R[x_1,\ldots,x_n]_{\le M}$, $d=\dim\mathcal V=\binom{n+M}{M}$. We call a finite positive measure \emph{norming} if $\int |f|\,d\mu$ defines a norm on $\mathcal V$. For a norming positive atomic measure $\nu=\sum_i w_i\delta_{x_i}$ of mass $T$ set
\[
 \rho_\nu(x)=\max_{0\ne f\in\mathcal V}\frac{|f(x)|}{\int |f|\,d\nu},
 \qquad d_\nu(x,y)=\inf_\Gamma\int_\Gamma \rho_\nu\,d\ell .
\]
The maximum is over a compact unit sphere after normalization. The density is continuous, semialgebraic in all the data and at least $1/T$. The infimum is over rectifiable paths joining $x$ to $y$. Inscribed polygonal approximation and uniform continuity on compact sets give the same infimum over polygonal paths.

\begin{lemma}[Quadrature and return paths]\label{lem:quadrature}
Let $\mu$ be the norming occupation measure of an absolutely continuous path starting at zero with speed at most $A$ almost everywhere. Then $\mu$ admits a norming quadrature $\nu$ on at most $d^2+d$ points of the path. It integrates every $f\in\mathcal V$ exactly and satisfies $\max_i d_\nu(0,x_i)\le Ad$. Conversely, every such atomic measure with a uniform bound on the travel costs admits a closed polygonal path from zero of duration $T$ with the same moments. Its speed bound depends only on the cost bound and $d$.
\end{lemma}
\begin{proof}

Choose a basis $f_1,\ldots,f_d$ of $\mathcal V$ such that each $f_i$ and its coordinate functional have norm one for the $L^1(\mu)$ norm and its dual, respectively. To see existence, maximize the absolute determinant among all $d$-tuples in the unit ball in fixed coordinates. Replacement of one column shows that the associated coordinate functional has norm at most one, and evaluation on that basis vector gives equality. For each $j$ there exists $z_j$ with $|z_j|\le1$ and
$\int z_j f_i\,d\mu=\delta_{ij}$, by Hahn--Banach extension to $L^1(\mu)$ and its dual representation.

Push $\mu/T$ forward by $x\mapsto(x,z_1(x),\ldots,z_d(x))$ into $\operatorname{supp}\mu\times[-1,1]^d$. On this compact product, with coordinates $(x,Z)$, apply Carath\'eodory's theorem to the barycenter of the continuous map with entries $f_i(x)$ and $Z_j f_i(x)$. The image lies in an affine hyperplane since $1\in\mathcal V$. Multiplication by $T$ gives a quadrature with at most $d+d^2$ atoms, at points on the original path and with auxiliary coordinates in $[-1,1]^d$. Project to the $x$ coordinates to obtain $\nu$. It agrees with $\mu$ on every member of $\mathcal V$, and for $f=\sum_i u_i f_i$ the auxiliary coordinates give
\[
 \int |f|\,d\nu\ge\max_i|u_i|,\qquad
 \rho_\nu(x)\le\sum_i|f_i(x)| .
\]
In particular $\int\rho_\nu\,d\mu\le d$. The original path up to any visit to a selected point has weighted length at most $A\int\rho_\nu\,d\mu\le Ad$. This proves the forward implication.

Conversely, choose for each atom a polygonal path from zero with weighted length uniformly bounded. Traverse each path and its reverse at a common constant speed $B$. Since the number of atoms is bounded, choosing $B$ large enough gives a total travel occupation measure $\omega$ satisfying $\int\rho_\nu\,d\omega\le1/2$. Thus
\[
 \left|\int f\,d\omega\right|\le\tfrac12\sum_i w_i|f(x_i)|\qquad(f\in\mathcal V).
\]
By separation in $\mathcal V^*$ this means there are $|a_i|\le w_i/2$ such that
$\int f\,d\omega=\sum_i a_i f(x_i)$ for all $f\in\mathcal V$. Indeed the right side of the inequality is the support function of the compact convex set of all such sums of weighted evaluations. Wait for $w_i-a_i$ at the corresponding atom on each round trip. The total occupation now agrees with $\nu$ on $\mathcal V$. In particular the total time is exactly $T$, by testing $1$. This proves the converse.
\end{proof}

\subsection{Prescribing the translated endpoint}
A closed horizontal path based at zero with occupation measure $\mu$ has vertical endpoint, from initial state $(\xi,\eta)$,
\[
 \eta+(\tau-t_0)P(\xi)+\int V(x)(\xi)\,d\mu(x),\qquad
 V(x)(\xi)=P(\xi+x)-P(\xi).
\]
This formula includes the initial wait, even if the duration of the active path varies irregularly with the parameter. Smoothness of the coefficient vector of the integral follows from joint smoothness by differentiating in $\xi$. Conversely a smooth coefficient vector gives a jointly smooth endpoint.

Fix $s\ge2$, $z\ne0$ and let $E=\Span\{V(x):x\in\R^n\}$. Set $K=(s+1)M$. A jet is a polynomial $J=\sum_{j=2}^K\lambda^jJ_j$ with $J_j\in E$, $J_j(0)=0$ for $j<s$ and $J_s(0)=z$. The norm below is the maximum of the absolute polynomial coefficients in $\xi$.

\begin{lemma}[Correction at a prescribed order]\label{lem:jets}
The vertical order $s$ for $(0,z)$ is attainable if and only if one jet $J$ and a constant $C$ admit, for every sufficiently small $\lambda>0$, a positive norming atomic measure of mass $\lambda$ on at most $d^2+d$ points such that
\begin{equation}\label{eq:general-fixed}
 \left\|\int V\,d\nu-J(\lambda)\right\|\le C\lambda^{K+1},
 \qquad\max_i d_\nu(0,x_i)\le C .
\end{equation}
The resulting endpoint can be taken polynomial, of degree at most $K+1$ in $\lambda$.
\end{lemma}
\begin{proof}
Close the given path by a linear return in time $\lambda$ from its terminal horizontal displacement $O(\lambda^{s+1})$. Its extra translated contribution is smooth and of order at least $s+2$. Append finitely many returning triangular excursions with peaks $\lambda^{s+1}v_i$ and durations $\lambda$, choosing the $v_i$ so that evaluation on them is injective on $\mathcal V$. Such a choice exists since the evaluation functionals span the dual. Dilation preserves injectivity, so the occupation measure is norming. The added terms are polynomial and at zero are $O(\lambda^{s+2})$.

Pad to duration $L\lambda$. Use the resulting path at $c\lambda$ in duration $\lambda$, with $c=L^{1/(s-1)}$. This divides the old integral at $c\lambda$ by $Lc$ and preserves the leading coefficient since $c^s=Lc$. The rescaled translated increment is smooth and coefficientwise $O(\lambda^2)$. Its Taylor polynomial through degree $K$ belongs to $E$ coefficientwise. Lemma~\ref{lem:quadrature} gives the claimed test.

Conversely realize the given moments by Lemma~\ref{lem:quadrature}. Write
\[
 V(x)=\sum_{1\le|\alpha|\le M}x^\alpha V_\alpha .
\]
The vectors $V_\alpha$ span $E$, by testing against linear functionals. Choose points $v_i$ such that the square matrix $(v_i^\alpha)_{\alpha,i}$ on the displayed nonconstant monomials is invertible. Append one triangular return excursion with peak $\lambda^{s+1}v_i$ and duration $(B+u_i)\lambda$ per point. The contribution at $u_i=0$ is polynomial, of degree at most $K+1$ and order at least $s+2$. The change from this baseline is
\[
 \sum_\alpha\frac{\lambda^{1+(s+1)|\alpha|}}{|\alpha|+1}
       \left(\sum_i v_i^\alpha u_i\right)V_\alpha .
\]
Apply a fixed linear right inverse of $(c_\alpha)\mapsto\sum_\alpha c_\alpha V_\alpha$ to $J-\int V\,d\nu$. Divide the resulting coefficients by the displayed factors and invert the evaluation matrix. The $u_i$ remain bounded because $1+(s+1)|\alpha|\le K+1$. Choose $B$ larger than this bound by at least one. All speeds are bounded and the total duration is $O(\lambda)$. The translated increment equals $J$ plus the baseline. A constant time dilation by $A\ge1$ makes all speeds admissible and multiplies the increment by $A$. Replacing $\lambda$ by $A^{-1/s}\lambda$ restores its leading value. Placing the entire path immediately before $\tau$ proves the assertion.
\end{proof}

\section{Short paths for a variable density}\label{sec:weighted-geometry}
\subsection{A common cover for all sublevels}
We first construct a finite cover independent of the level of the density. Any two points in the same member can be joined by a path along which the density never exceeds the larger endpoint value. The path may leave that member. The single cover for all levels is needed when we compare points at different length scales.

\begin{lemma}[Open bands with a preferred direction]\label{lem:preferred-band}
Let $D\subset \R^n$ be a bounded open semialgebraic set, $n\ge1$, and let $f$ be continuous and semialgebraic on $\overline D$. There are finitely many open bands in $D$ whose closures cover $\overline D$. In orthogonal coordinates depending on the band, each has the form
\[
 \{(x,u):x\in U,\ \ell(x)<u<h(x)\},
\]
where $U$ is open, $\ell,h$ are Lipschitz, and any two points of $U$ can be joined in $U$ by a semialgebraic path of length at most a constant times their distance. On the band $f$ is $C^1$ and either constant or satisfies $\partial_u f\ge c|\nabla f|>0$. The construction is uniform in semialgebraic families, with $c>0$, the Lipschitz bounds and the length factor depending only on $n$.
\end{lemma}
\begin{proof}
We give the open-set version of the argument for Lipschitz cell decomposition in \cite[Theorem 3.1.18]{Valette}. All cylindrical decompositions are semialgebraic, with parameters placed first. Closures and interiors refer to individual fibers.

Fix $\delta>0$. A bounded open semialgebraic set in dimension $j$ can be covered up to a nowhere dense set by finitely many open pieces whose boundaries are each contained in at most $2j$ $C^1$ hypersurface pieces (possibly disconnected), together with an exceptional set of dimension at most $j-2$. On each hypersurface piece one can orient the unit normals within $\delta$ of one fixed direction. In dimension one use intervals. For the induction apply $C^1$ cylindrical decomposition and keep the open bands over open bases. Subdivide each base by the membership of the unit normals to its two bounding graphs in a fixed finite cover of the sphere by caps of radius $\delta$. Apply induction on the interiors of the resulting base pieces. Over each new base the two bounding graphs supply two hypersurfaces. All other boundary points lie over the base boundary, where the hypersurfaces from the induction lift vertically and the lifted exceptional set has dimension at most $j-2$. This proves the assertion. Only sets of smaller dimension have been discarded, by the semialgebraic dimension bound for frontiers.

For any list of at most $2n+1$ unit vectors there is a unit vector $e$ whose scalar products with all of them have absolute value at least $2\delta$, with $\delta>0$ depending only on $n$. Moreover $e$ can be taken from a fixed finite set. Indeed one can avoid finitely many equators, then use compactness of the space of lists. Use this $\delta$ in the preceding construction. On the dense open locus in $D$ where $f$ is $C^1$, separate the zero-gradient locus and finitely many caps of radius $\delta$ for the nonzero gradient directions, again keeping the interiors. Apply the open decomposition above to each. On each resulting piece take $e$ as above for the at most $2n$ preferred boundary normals and the gradient cap center, if present. After a possible reversal of $e$, the gradient is either zero throughout or has component along $e$ at least $\delta|\nabla f|>0$.

Apply $C^1$ cylindrical decomposition with $e$ last, adapted to the boundary of this open piece. Over each full-dimensional open base use the intervals between successive boundary graphs, ignoring any additional sections of the decomposition. Such an open band is connected and avoids the boundary. Keep it if it lies inside the piece. Both of its bounding graphs then belong to the boundary, since the piece is bounded. Each graph has gradient bounded by $1/\delta$. The exceptional set and the relative frontiers of the intersections with the finitely many hypersurfaces have smaller dimension. Hence the graph agrees locally with a boundary hypersurface on a relatively open dense subset. Its unit normal therefore has scalar product of absolute value at least $\delta$ with $e$ on this dense subset, hence everywhere by continuity.

To finish, prove simultaneously by induction the unweighted assertion that every bounded open semialgebraic set admits a finite collection of open subsets with dense union, each admitting short semialgebraic paths within itself with a length factor depending only on dimension. In dimension zero this is trivial. Apply the unweighted assertion in dimension $n-1$ to each open base and restrict the band to the resulting open subsets $U$. Integration along the short base paths shows that both bounding functions are Lipschitz on $U$. For two interior points of the restricted band join the base points by a short path in $U$, interpolate the two heights linearly, and clamp the result between the bounding functions along the path, shifted inwards by a common positive amount smaller than both endpoint clearances and half the minimum width along the path. The variation of the clamped height is bounded by the absolute difference of endpoint heights plus the variations of both bounding functions along the base path. This gives the unweighted assertion in dimension $n$. Each band is now connected, so a vanishing gradient gives a constant function there. The union of the bands is dense in $D$, and their finitely many closures cover $\overline D$.
\end{proof}

\begin{lemma}[Short paths in sublevel sets]\label{lem:cost-colors}
Let $D\subset\R^n$ be a bounded open semialgebraic set and $f$ a continuous semialgebraic function on $\overline D$. There is a finite cover of $\overline D$ by closed semialgebraic sets $A_i$ with the following property. For $p,q\in A_i$ one can choose a semialgebraic path in $\overline D$ joining them, of length at most $C|p-q|$, on which
\[
 f\le\max\{f(p),f(q)\}.
\]
The cover and paths can be chosen in semialgebraic families, uniformly and effectively in semialgebraic parameters for $D,f$.
\end{lemma}
\begin{proof}
We argue by induction on $n$, starting with points. Use the bands of Lemma~\ref{lem:preferred-band}. On each band the functions $\ell,h$ extend uniquely by continuity to $\overline U$, and its closure is the closed band given by $\ell\le u\le h$ over $\overline U$. We construct the desired closed pieces on each closed band. Set $g(x)=f(x,\ell(x))$. If $f$ is constant on the band, put $B_t=h$ for all $t$.

In the increasing case, for $x\in U$ define $b_t(x)$ as the largest height in $[\ell(x),h(x)]$ with $f(x,u)\le t$, taking $\ell(x)$ if the set is empty. Strict increase along each fiber over $U$ and continuity on the closed band imply continuity of $b_t$, including at a clipped endpoint. It is uniformly Lipschitz on $U$. In fact on the region where the height is interior, implicit differentiation gives $|\nabla b_t|\le1/c$. Elsewhere $b_t$ equals one of the two boundary functions. On a short semialgebraic path in $U$ as in Lemma~\ref{lem:preferred-band}, only finitely many subarcs are needed for these three cases. Summing the variation estimates along the path proves the Lipschitz bound. Extend $b_t$ to $\overline U$ and put $B_t=\lim_{s\downarrow t} b_s$. These functions are still uniformly Lipschitz and semialgebraic. For $g(x)=f(x,\ell(x))\le t$ the sublevel fiber over $x\in\overline U$ is precisely $[\ell(x),B_t(x)]$. Indeed $f$ is nondecreasing on each closed fiber by continuity. At any height with $f\le t$, approximation by interior fibers gives the upper bound $b_s(x)$ for every $s>t$. Conversely $g(x)<s$ implies $f(x,b_s(x))\le s$ by continuity, so $f(x,B_t(x))\le t$.

In either case apply the induction hypothesis to $g$ on $\overline U$ and take the closed portions of the band over the resulting closed sets. For endpoints $p,q$ in the same portion set $t=\max\{f(p),f(q)\}$. The base path lies in $\{g\le t\}$. Clamp the linear interpolation of heights along it to $[\ell,B_t]$. The variation of the resulting height is bounded by the absolute difference of endpoint heights plus the variations of $\ell$ and $B_t$ along the base path. Their uniform Lipschitz bounds give the required length estimate.

For effectiveness one can search over finite descriptions of covers and path graphs, allowing auxiliary real constants. It suffices to require the paths to stay in $\overline D\cap\{f\le\max(f(p),f(q))\}$ and within distance $C|p-q|$ of $p$. These are first-order requirements, as are closedness, coverage, continuity and the endpoint conditions. The search asks for a single description valid for all parameter values. Real quantifier elimination verifies each candidate, and the existence proof guarantees termination. Auxiliary constants can be chosen real algebraic for a family defined over the rationals by the transfer principle for real closed fields. The weaker radius requirement implies a uniform length bound by the uniformly bounded number of coordinate monotonicity intervals in a semialgebraic family.
\end{proof}

\subsection{Comparison of weighted lengths}
\begin{theorem}[Paths of bounded description complexity]\label{th:weighted-paths}
Let $f$ be a positive continuous semialgebraic function on a closed Euclidean ball $X$. There is a semialgebraic family of continuous paths in $X$ and a constant $C$ such that any rectifiable path $\gamma$ in $X$ can be replaced by a path in this family with the same endpoints and
\[
  \int_{\rm replacement} f\,d\ell\ \le\ C\int_\gamma f\,d\ell .
\]
The family can be constructed effectively and the comparison is uniform when the ball and function vary in a semialgebraic family.
\end{theorem}
\begin{proof}
The assertion for a singleton ball is immediate. Otherwise use the closed cover $A_1,\ldots,A_m$ and the connecting paths of Lemma~\ref{lem:cost-colors}. Call the indices of the cover colors. Fix a point $p\in X$ temporarily. For $r>0$ put
\[
 m_i(r)=\min\{f(z):z\in A_i,\ |z-p|\le2r\},
\]
using $+\infty$ when the set is empty. Choose a semialgebraic minimizer $z_i(r)$ wherever the minimum is finite, for instance the lexicographically first one. Each $m_i$ is nonincreasing. The ranking of the $m$ functions, with ties settled by index, is constant on the elements of a partition of the radius axis into at most $P$ intervals and points, with $P$ uniform. Such bounds follow by quantifier elimination and counting roots in one variable.

\paragraph{A family of short connections.}
For $0<a\le b$ and $x,y\in A_i$ with $|x-p|\le2a$ and $|y-p|\le2b$, join $x$ to $z_i(a)$ and $z_i(b)$ to $y$ by the paths of Lemma~\ref{lem:cost-colors}. In between, follow $z_i(r)$ from $a$ to $b$, filling each jump, including any endpoint jump, by the same lemma. The one-sided limits belong to $A_i$ by closedness. The number of continuous pieces and coordinate monotonicity intervals is uniformly bounded by semialgebraicity. These connections, allowing all $p,i,a,b,x,y$, together with their reversals and straight segments, form an effective semialgebraic family $\mathcal F$. One may concatenate the finitely many pieces on successive intervals of equal length. All breakpoints and one-sided limits are definable by real first-order formulas, after partition into cases by the finite number of pieces.

If $b/a$ is a power of two, the cost of this connection is at most
\begin{equation}\label{eq:profile-cost}
 C_0\left(a f(x)+b f(y)+
 \sum_{r=a,2a,\ldots,b} r\,m_i(r)\right).
\end{equation}
Indeed the initial and final connections have lengths at most a constant times $a$ and $b$, respectively, and densities bounded by $f(x)$ and $f(y)$. On an interval $[r,2r]\subseteq[a,b]$ the selector lies within $4r$ of $p$. Its continuous pieces have total length $O(r)$ by coordinate monotonicity. Its jumps within the interval have total connecting length $O(r)$ by the uniform bound on their number. The density is at most $m_i(r)$ on these pieces and connections, using only the limits from within the interval at its endpoints. At a shared endpoint one goes through the selected value there. This proves~\eqref{eq:profile-cost}. The dyadic subdivision is used only to estimate the cost. The construction of the path in $\mathcal F$ does not depend on the number of scales.

\paragraph{A count of connecting paths.}
Assume $\gamma:[0,L]\to X$ is parametrized by arclength, with $L>0$, and write $W=\int_0^L f(\gamma(u))\,du$. Let $g(u)$ be the least number of paths from $\mathcal F$ needed to reach $\gamma(u)$ from $\gamma(0)$, with each path having cost at most $C_1W$, where $C_1=1+64C_0$. Take $g(0)=0$ by allowing an empty chain. These integers are finite since the chord between any two points of $X$ can be subdivided into short segments. Since $f$ is bounded on $X$, sufficiently close parameter values have counts differing by at most one. Linearly interpolating $g$ on a sufficiently fine uniform mesh gives a continuous function $G$ with $|G-g|\le1$, $G(0)=0$ and $G(L)=g(L)$. In particular,
\begin{equation}\label{eq:score}
 |G(u)-G(v)|\le3
\end{equation}
whenever a single path of $\mathcal F$ of cost at most $C_1 W$ connects $\gamma(u)$ and $\gamma(v)$.

\paragraph{Nested intervals.}
Suppose $g(L)$ is large. Starting with $I_0=[0,L]$, we construct closed nested intervals $I_j$ of lengths $L_j$ with $0<L_{j+1}\le L_j/2$. At stage $j$ choose $I_{j+1}$ so that throughout it $G$ stays at distance greater than three from each of at most $m$ values prescribed at the previous stage. There are no exclusions at stage zero. If the absolute endpoint difference of $G$ on $I_j$ is $R$, one half of $I_j$ has absolute endpoint difference at least $R/2$. From the range between the endpoint values of the chosen half remove the closed intervals of radius three around the excluded values. Provided $R>12m$, some remaining interval contains a closed interval of length at least
\[
 \frac{R/2-6m}{2(m+1)} .
\]
By continuity, take a subinterval of that half on which $G$ crosses this closed interval without leaving it, using a first arrival at the farther end and the last preceding visit to the nearer end. This subinterval is $I_{j+1}$. In particular any prescribed finite number of stages can be carried out if $g(L)$ exceeds an effectively computable bound.

Assign to stage $j$ all radii $r=L2^{-k}$, $k\ge0$, for which $L_{j+1}<r\le L_j$. There is at least one such radius. Take the longer of the two portions of $I_j$ outside $I_{j+1}$. It has length at least $L_j/4$. On this side choose $u_r$ minimizing $f(\gamma(u))$ at parameter distances between $r/8$ and $r/4$ from $I_{j+1}$. Put $x_r=\gamma(u_r)$ and give $x_r$ any color $i_r$ with $x_r\in A_{i_r}$. The intervals of minimization have disjoint interiors within a stage and across stages. Thus
\begin{equation}\label{eq:profile-budget}
 \sum_r r f(x_r)\le8W .
\end{equation}
For each color occurring at this stage, retain one of its selected values $G(u_r)$ for exclusion when choosing $I_{j+2}$. This finishes the stage. All points selected at stages $j+2$ or later have values of $G$ differing from every retained value at stage $j$ by more than three.

\paragraph{Counting the stages.}
After $N$ stages choose $p=\gamma(v)$ for any $v\in I_N$. Every selected point satisfies $|x_r-p|\le r/4+L_{j+1}<2r$ at its stage $j$. In the ordered list of scales divide the radii into at most $P$ consecutive runs on which the order of the $m_i(r)$ is fixed. Omit for the moment the stages straddling a division between runs. At most $P-1$ stages are omitted.

Consider a consecutive block of complete stages in one run. Among all colors occurring there take the first color $i$ in the fixed order. At every radius in this block we have
\[
 m_i(r)\le m_{i_r}(r)\le f(x_r).
\]
Consequently any two selected points of color $i$ in the block admit the connection~\eqref{eq:profile-cost} at cost at most $C_1W$ by~\eqref{eq:profile-budget}. Their $G$ values differ by at most three. Thus color $i$ occurs in at most two consecutive stages, since the value retained at the first such stage was excluded two stages later. Removing these stages leaves at most two consecutive blocks, each with one fewer available color. Induction shows that a block with at most $m$ colors has at most $2(2^m-1)$ stages. Therefore
\[
 N\le P\cdot 2(2^m-1)+P-1 .
\]
Write $N_*$ for the right-hand side and define $B_0=0$, $B_{j+1}=4(m+1)B_j+12m$. If $g(L)>B_{N_*+1}$, the endpoint-difference estimate would permit $N_*+1$ stages. Thus $g(L)\le B_{N_*+1}$. Concatenating at most that many members of $\mathcal F$ gives the claimed bound with $C=B_{N_*+1}C_1$. Constant paths may be used for padding. The case $L=0$ is immediate.
\end{proof}

\section{Eliminating the travel condition}
\subsection{Positive integrals and logarithmic factors}
We write $A\asymp B$ for inequalities in both directions up to positive constants independent of the parameters. A semialgebraic family of curves need not have semialgebraic weighted lengths. For instance, integrating $1/x$ along $[\lambda,1]$ gives $\log(1/\lambda)$. The absence of cancellation in a positive integral permits a finite test for boundedness along some choice of parameters.

\begin{lemma}[Positive one-dimensional integrals]\label{lem:semilog}
Let $f(t,z)\ge0$ be semialgebraic for $0<t<1$ and parameters $z$ in a semialgebraic set. After an effective finite semialgebraic partition of parameter space, the integral is either infinite or satisfies
\[
 \int_0^1 f(t,z)\,dt \asymp A_0(z)+\sum_{i=1}^m A_i(z)\log B_i(z),
 \qquad A_i\ge0,\quad B_i\ge2 ,
\]
where the functions on the right are semialgebraic and effectively computable. The comparison constants are uniform on each piece.
\end{lemma}
\begin{proof}
Use real quantifier elimination to describe the graph by polynomial signs. Specialize the parameters and discard polynomials that vanish identically in $(t,y)$. At every point of the graph some remaining polynomial vanishes, since otherwise the graph contains an open set. Apart from finitely many values of $t$, no such polynomial vanishes identically in $y$. Hence wherever $y=f(t,z)>0$ we can use an equation $\sum_{j=0}^n a_j(t)y^j=0$ with at least two nonzero terms. One term of largest absolute value and another at least $1/n$ times as large give, after ordering their indices $i<j$,
\[
 f(t,z)\asymp |a_i(t)/a_j(t)|^{1/(j-i)}.
\]
The choice is by semialgebraic conditions. These conditions split the $t$-interval into a uniformly bounded number of intervals and points. Indeed, after elimination one need only order the real roots of the sign polynomials in $t$. Discard the points and the intervals on which $f=0$.

Factor the two nonzero coefficient polynomials over $\mathbb C$. Their leading coefficients and roots, including multiplicities, can be specified by real polynomial conditions and ordered lexicographically. Partition each interval according to the nearest real part $c$ of any of these roots and the side of $c$. For each root $\zeta$ we have
\[
 \tfrac12\max\{|t-c|,|\zeta-c|\}\le |t-\zeta|
 \le 2\max\{|t-c|,|\zeta-c|\}.
\]
The lower bound follows from $|t-c|\le|t-\zeta|$ and the triangle inequality. Split further at $|t-c|=|\zeta-c|$. This gives $f\asymp C(z)|t-c|^r$ with a positive semialgebraic coefficient and a rational exponent from a fixed finite list. If there are no roots take $r=0$. All endpoints and all case distinctions are semialgebraic.

Integrate on the corresponding range $u<|t-c|<v$. Divergence is detected by $u=0$ and $r\le-1$. For $r\ne-1$ the finite integral of the comparison function is semialgebraic. For $r=-1$ it is $C(z)\log(v/u)$. When $v/u<2$ use $\log(v/u)\asymp v/u-1$ instead. Summation proves the assertion, with no cancellation since the integrand is nonnegative.
\end{proof}

\subsection{Deciding a prescribed order and testing for existence}\label{sec:final-decision}

We first describe the use of weighted length in a family of measures. Apply Theorem~\ref{th:weighted-paths} on the closed unit ball with density $\rho_\nu$. All parameters in this invocation, including the points and weights of the measure, range over semialgebraic sets. The norm condition and the graph of the maximum defining $\rho_\nu$ are first-order conditions. For fixed dimensions and degrees the number of atoms is bounded. If $\nu$ has mass $T\to0$ and the travel costs stay bounded, paths with cost within one of each infimum have ordinary length $O(T)$ since $\rho_\nu\ge1/T$. Thus the restriction to the unit ball loses no such family. The paths supplied by the theorem can be chosen independently for the different atoms. Along sequences with $T\to0$, the distances are uniformly bounded if and only if such paths can be chosen with uniformly bounded costs.

\begin{lemma}[Selection with bounded travel]\label{lem:bounded-travel}
Let $(T,v)$ range over a semialgebraic set with $T>0$, where $v$ includes the nodes and weights of a norming atomic measure of mass $T$ with a bounded number of atoms. Suppose the variables $(T,v)$ are bounded. At a prescribed point $(0,v_0)$ the existence of a sequence approaching it with all travel costs uniformly bounded is effectively semialgebraic. If such a sequence exists, one may take $(T,v)$ on a real analytic semialgebraic arc entering the set, along which the costs stay bounded. For any specified positive coordinate tending to zero, one can choose the arc parameter so that its order of vanishing is bounded effectively in terms of the numbers of variables and polynomials and their degrees.
\end{lemma}
\begin{proof}
Take the paths just constructed and sum their costs. Apply Lemma~\ref{lem:semilog} to the density times speed on their parameter intervals, using the derivative where it exists and zero elsewhere. The derivative is semialgebraic by its limit definition. The length identity follows on each of finitely many smooth monotone pieces by taking one-sided limits. On a piece of the resulting parameter partition the cost is comparable to $A_0+\sum_i A_i\log B_i$, with nonnegative coefficients and $B_i\ge2$. Infinite costs can be discarded.

Pass to a subsequence on a single piece. There is a subset $I\subseteq\{1,\ldots,m\}$ such that, for a constant $C$, all $A_i$ including $A_0$ are at most $C$, the $B_i$ for $i\in I$ are at most $C$, and the $A_i$ for $i\notin I$, $i>0$, tend to zero. This follows by passing to subsequences on which each $B_i$ stays bounded or tends to infinity. Conversely, impose these bounds and project away the path parameters, keeping $(T,v)$ and the coefficients required to tend to zero. Test whether $(0,v_0,0)$ is in the closure of the projection. Take the disjunction over pieces and subsets $I$, quantifying $C$ existentially. These are real first-order conditions.

If the closure test holds, take a semialgebraic arc approaching the prescribed point in the projection. On this arc lift the omitted data by semialgebraic choice. The retained $A_i$ that vanish are either zero or $O(t^\alpha)$ for some $\alpha>0$ in an analytic parameter $t$. Each lifted $B_i$ grows at most like a power of $1/t$ by one-variable semialgebraic growth. Thus the omitted logarithmic products are bounded and indeed tend to zero. The lifted path parameters need no regularity at the origin.

For the effective assertion first eliminate the projection quantifiers. The quantitative curve selection theorem of Basu and Roy~\cite[Theorem~4 of the preprint]{BR22} gives a semialgebraic arc on an algebraic curve of computably bounded degree. In ambient dimension $N$ with degrees at most $d\ge2$ one may use the bound
\[
 A=(2d+6)(2d+5)^{N-1},\qquad
 A'=5\bigl(N(2d+4)+2\bigr)A,\qquad B_*=4d A^2(A')^2 .
\]
On a short interval the arc lies on one half-branch of an irreducible component of degree at most $B_*$. At the corresponding real point of the projective normalization choose a local uniformizer defined over $\R$, with sign chosen to be positive on the selected half-branch. This makes the retained coordinates analytic and semialgebraic on the selected half-branch. A coordinate positive there and zero at the limit has order at most the degree of the curve, by intersection with the corresponding coordinate hyperplane. Take the maximum over the finite list of formats. The estimate concerns only the retained coordinates. It is unaffected by the elimination of unbounded path parameters.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:decision}]
\emph{Horizontal coefficients.}
At order one the vertical coefficient must be zero because $|x|=O(\lambda)$ and $P(0)=0$. Every purely horizontal target is attainable at every order, using a final segment of length $C\lambda$ with control $\lambda^{s-1}p/C$ for sufficiently large $C$. For $z\ne0$ and $s\ge2$ one can remove a horizontal coefficient by a linear return of duration $\lambda$, or add it to a closed path by a final displacement $\lambda^s p$ in time $\lambda$. Either change costs $O(\lambda^{s+1})$ vertically. A return from a smooth endpoint has smooth translated contribution because $P$ is polynomial. It therefore suffices to treat $(0,z)$ with $z\ne0$.

\emph{A prescribed order.}
In Lemma~\ref{lem:jets} quantify the jet $J$ and its error bound $C$ existentially before the closure test, keeping both fixed along the sequence. The travel bound may be chosen independently, since the larger of the two bounds suffices in~\eqref{eq:general-fixed}. By Lemma~\ref{lem:bounded-travel} it suffices to test for a sequence with the jet inequality and bounded travel. The analytic arc in that lemma has mass coordinate $\lambda$ taking every sufficiently small positive value, and all nodes tend to zero. The jet and moment requirements are polynomial conditions, including membership of the jet coefficients in the span of the $V_\alpha$. Lemma~\ref{lem:jets} now gives the polynomial endpoint. For a nonzero horizontal component the final straight segment also contributes a polynomial in the parameters. This proves the first assertion.

\emph{Existence at some order.}
Here the order is unknown, so we impose no jet bound. Use the polynomial observables of degree at most $M$ and test for a sequence of norming atomic measures with at most $d^2+d$ atoms, where $d=\binom{n+M}{M}$. Require
\begin{equation}\label{eq:free-order}
 T\to0,\qquad c\to0,\quad c>0,\qquad
 \int P\,d\nu=c z',\qquad z'\to z,\qquad
 \max_i d_\nu(0,x_i)=O(1).
\end{equation}
Here $T$ is the mass. For the closure test also require the nodes and weights to tend to zero. This follows already from the mass and travel bounds. One may impose $T,c\le1$, $|x_i|\le1$, $|z'-z|\le1$, and take a finite disjunction over cardinalities. Lemma~\ref{lem:bounded-travel} decides this condition and supplies an arc if the answer is affirmative.

Indeed a Knobloch variation of order $a$ in a window $O(\lambda^\kappa)$ gives such a sequence with $c=\lambda^a$. Fix the terminal time. Close the path by a linear return in time $\lambda^\kappa$. The final horizontal displacement is both $O(c)$ and $O(\lambda^\kappa)$, so the return is bounded in speed and contributes $O(c\lambda^\kappa)$ vertically. Append unisolvent tents of duration and height proportional to $\lambda^l$ with an integer $l>\max(a,\kappa)$. They make the occupation measure norming and contribute $o(c)$ at zero. Apply Lemma~\ref{lem:quadrature} to this enlarged path. Only its endpoint asymptotics and uniform speed bound are used here.

Conversely use the analytic arc of Lemma~\ref{lem:bounded-travel}, writing $T=T(\theta)$, $c(\theta)=c_0\theta^a+O(\theta^{a+1})$, $c_0>0$. The paths with adjusted waits from Lemma~\ref{lem:quadrature} realize the polynomial moments of $\nu(\theta)$ exactly, with uniformly bounded speed and duration $T(\theta)=O(\theta)$. Their integrated translated increment is
\[
 \sum_i w_i(\theta)\bigl[P(\xi+x_i(\theta))-P(\xi)\bigr],
\]
which is jointly analytic, including at $\theta=0$. No dependence of the chosen travel paths on $\theta$ enters this expression. At zero it equals $c_0\theta^a z+O(\theta^{a+1})$. The bound on the nodes gives $c=O(T^2)$ because $z\ne0$. In particular $a\ge2$. Dilating time by a fixed constant and rescaling the parameter by a positive constant put the controls inside a compact ball in the admissible neighborhood and normalize the coefficient. Adding the horizontal segment gives the requested vector. Every variation with window $O(\lambda)$ also satisfies the window condition of Knobloch, by taking any $0<\kappa<1$ for small $\lambda$.

\emph{A uniform tail.}
Take $B\ge2$ at least the largest bound for the order of the coordinate $c$ in the finitely many tests above. It depends only on $n,r,M$ since the coefficients and target were free parameters throughout. For the closed variation of order $a\le B$ substitute $\theta=\lambda^j$ and stretch its active duration by $\lambda^{-b}$, $0\le b\le j-1$ an integer, dividing its controls by the same factor. The displacement path is unchanged and the integrated translated increment is multiplied by $\lambda^{-b}$. That increment was analytic and $O(\theta^2)$ coefficientwise before substitution, so it remains analytic. The duration is $O(\lambda^{j-b})$. The orders obtained are all integers in
\[
 [(a-1)j+1,\,aj],\qquad j=1,2,\ldots .
\]
Successive intervals have no gap for $j\ge a-1$. Adding the horizontal segment at the new order proves the asserted tail. For a decision procedure, compute the degree bound after elimination in the tests for~\eqref{eq:free-order}, decide nonemptiness, and in the nonempty case apply the individual tests at $1\le s<B^2$. The tail requires no further tests.
\end{proof}

The proof also gives a criterion for the cone directly from sequences of attainable points. A sequence of closed horizontal excursions of vanishing duration and uniformly bounded speed with vertical displacements $c_j(z+o(1))$, $c_j\downarrow0$, suffices. Apply the same quadrature argument, appending unisolvent tents of height and duration $o(c_j)$. In particular, the polynomial integrator admits a jointly analytic variation at some finite order whenever it has such a sequence.

\begin{corollary}[Point variations and smooth endpoints]\label{cor:any-point}
Keep the window $O(\lambda)$ and the uniform control bound, but impose only the expansion $\lambda^s(p,z)+o(\lambda^s)$ from the origin. For every fixed $s$ this condition is effectively semialgebraic for~\eqref{eq:general-integrator}. A nonzero target is attainable in this sense at some order if and only if it is attainable at some order with a jointly smooth endpoint. Thus the least point order is also computable on exact algebraic data.
\end{corollary}
\begin{proof}
The horizontal reduction is unchanged. For $s\ge2$ and $z\ne0$ take $T=\lambda$ and $c=T^s$ in~\eqref{eq:free-order}. Given a point variation, close it and add norming tents as in the prescribed-order proof. Normalize the duration by the same constant rescaling. The ratio of the new vertical displacement to $\lambda^s$ still tends to $z$. Quadrature gives the required sequence. Conversely impose $c=T^s$ before applying Lemma~\ref{lem:bounded-travel}. The resulting arc takes every small value of $T$. The corrected waits realize the exact displacement $T^s z'$ with $z'\to z$. A constant dilation and change of parameter yield an admissible point variation. The criterion for existence at some order follows by dropping the equation $c=T^s$ in the necessary condition and using Theorem~\ref{th:decision}. The upper bound for the smooth minimum therefore also bounds the point minimum.
\end{proof}

\subsection{A uniform number of analytic pieces}
At fixed order the smooth endpoint construction also allows a uniformly bounded number of control pieces analytic in physical time, with no regularity imposed on their choice as $\lambda$ varies. This fact helps distinguish the result from a bound on the number of straight segments.

Use the paths of Theorem~\ref{th:weighted-paths} in the quadrature construction. Semialgebraic decomposition splits each path into a uniformly bounded number of open analytic arcs on each of which one coordinate has derivative nonzero and maximal in absolute value. Constant pieces may be discarded. Write each arc as a graph over the selected coordinate $v$, on an interval $(a,b)$. With $v$ as parameter, its speed lies between one and $\sqrt n$. If smoothness up to the ends is required, choose $0<\delta<(b-a)/3$ so small that
\[
 \delta\,\max_{\rm arc}\rho_\nu\le 1 .
\]
Here the maximum includes the limiting endpoints. Travel the middle interval at constant coordinate speed $A$. For the two end intervals of width $\delta$ use
$v=a+\delta t^q$ and $v=b-\delta(1-t)^q$ in normalized time $0\le t\le1$, respectively. Reverse the traversal when $v$ decreases. A single positive integer $q$ suffices to remove the fractional powers from all the convergent Puiseux expansions at the graph ends. Indeed each coordinate on a short interval satisfies a nontrivial polynomial equation of bounded degree by the graph argument of Lemma~\ref{lem:semilog}. The ramification index is at most that degree by intersection with a coordinate line, so its factorial suffices. Give each end interval duration $\delta/A$. All speeds are then at most $q\sqrt n A$. The integral of the density against travel time on a full arc is at most its weighted length divided by $A$ plus $2/A$. The number of arcs is uniformly bounded, so taking $A$ large gives the same waiting-time correction as before. The translated moments are exact, and the final jet corrections require only a fixed number of straight segments.

\section{An undecidable minimum for finite words}\label{sec:counter-words}

Decision problems in nonlinear control depend on both the target and the allowed controls. Sontag proved NP-hardness for controllability of subsystems of bilinear systems~\cite{Son88}. Liu and Shevchenko proved undecidability of global controllability for polynomial systems~\cite{LS26}. Here we prescribe one local direction and an integer order. The drift is a polynomial of the fully controlled coordinates alone.

For general polynomial integrators, a bound on the number of straight segments has different consequences from a bound on the complexity of the curves used to reach the atoms. We give a family in which a piecewise quadratic horizontal path always attains the least smooth endpoint order. Whether a polygon with some uniform bound on the number of segments can attain the same order depends on a computation.

A \emph{smooth finite word} consists of a fixed finite number of constant-control segments within the terminal window. Their durations and control values extend smoothly to $\lambda=0$. A point variation uses only the expansion at the origin, with remainder $o(\lambda^s)$. A polygon is a horizontal path that is piecewise affine in physical time. A uniform bound on its segment count may depend on the system and the target.

\subsection{Encoding a computation by affine segments}
\begin{theorem}[Undecidability for smooth finite words]\label{th:counter-words}
There exist a fixed integer $m$ and two polynomials $P_1(n,x),P_2(n,x)$ with integer coefficients, of degree at most eight in $x\in\R^m$, such that for every $n\in\mathbb N$ both are nonnegative and vanish at $x=0$. Consider
\[
 \dot x=u,\qquad \dot y_i=P_i(n,x)\quad(i=1,2),\qquad |u|\le1 ,
\]
from zero, with a terminal window of length $O(\lambda)$. For the positive $y_2$ direction the least point and smooth endpoint orders are always seven. The least order for a smooth finite word is either seven or nine, and no algorithm decides which from $n$. In fact, the set of $n$ admitting order seven is the same for smooth finite words and for point variations by polygons with a uniformly bounded number of segments.
\end{theorem}

\begin{proof}
\emph{A fixed computation.}
Fix a deterministic register machine with a designated halt label $h$, a different initial label, and a family of initial configurations $q_*(n)$ for which reaching $h$ is undecidable. We use Korec's strongly universal machine~\cite[pp.~267--268, Main Theorem~(a1)]{Ko96}. In his definition choose a fixed index of a partial recursive function with undecidable domain, put its fixed code in the first input register and put $n$ in the second. Reaching the designated final state then tests membership in this domain. Any other terminal states may be replaced by loops.

Represent a configuration $q$ by the coordinate unit vector of its label followed by the register contents. Thus $q_*(n)$ has integer affine entries. A step consists of a label update and an integer translation of the registers, with a possible test of a single register for zero or nonzero. A decrement truncated at zero splits into two such cases. Extend these instructions to real register contents using the same zero and nonzero tests. The successor remains unique outside $h$, and from the prescribed input the computation stays in nonnegative integers. Whether a configuration eventually reaches $h$ is unchanged along every edge of this graph, even if traversed backwards.

There are quadratic and linear equations with integer coefficients in a vector $v$ describing the transitions. The vector includes two configurations $v^-,v^+$ and auxiliary coordinates. To give the equations, index the finitely many instruction branches by $j$, introduce coordinates $d_j$ with $d_j^2=d_j$ and $\sum_jd_j=1$, and multiply the affine equations for the two labels, the register updates and any zero test of branch $j$ by $d_j$. For a nonzero test on an old register $r$ introduce a separate coordinate $g_j$ and require $r g_j=d_j$. For an inactive branch one can take $g_j=0$. These equations project exactly onto the pairs of consecutive configurations. Denote their homogenizations by $F_l(\beta,V)$, using $\beta$ as homogenizing variable. For $\beta\ne0$ they test $v=V/\beta$.

\emph{Encoding steps by line segments.}
Use variables $a,b,w$ and
\[
 X=(\alpha,U,L,\beta,V,M,\theta),
\]
where $U$ has the dimension of a configuration, $V$ has the dimension of a transition including its auxiliary coordinates, and all remaining entries are scalars. Denote by $U_h$ the coordinate corresponding to the halt label. Let $\mathcal E$ consist of the differences of the two sides of the following equations.
\begin{align*}
 \alpha+\beta&=a,& \alpha L&=|U|^2,& \beta M&=|V|^2,\\
 F_l(\beta,V)&=0,&
 \beta U&=\theta V^-+(\alpha-\theta)V^+,&
 \beta\theta(\alpha-\theta)&=0 .
\end{align*}
Use one equation per coordinate in the vector equality. These are homogeneous in $(a,X)$ of degrees at most three.

At $a=1$, at least one of $\alpha,\beta$ is nonzero. If $\alpha\ne0$, read $q=U/\alpha$. To cover all points with $\beta=0$, adjoin vectors whose label blocks are not coordinate unit vectors as isolated vertices of the computation graph. None belongs to the component of the initial configuration. If $\beta\ne0$, read the transition $v=V/\beta$. If both are nonzero, $\theta$ is either $\alpha$ or zero and the configuration equals one of the two ends of the transition. In particular all readings at the same point lie in a single connected component of the undirected computation graph, with each transition identified with its two incident vertices. If $\beta=0$ the equations force $V=0$, and $\theta$ is free. If $\alpha=0$ they force $U=0$, so no halt coordinate can be detected there.

This component stays fixed along any straight segment in the zero set at $a=1$. Indeed, for affine functions $\alpha,U,L$ satisfying $\alpha L=|U|^2$, wherever $\alpha\ne0$,
\[
 0=L''=\frac{2}{\alpha}
    \left|U'-\frac{\alpha'}{\alpha}U\right|^2 .
\]
Hence $U/\alpha$ is constant there, with the same value on both sides of any isolated zero by affinity. The same argument applies to $V/\beta$. If both denominators are nonzero somewhere along the segment, the two constant readings are incident. Otherwise one denominator vanishes identically and the other is one. At a shared endpoint the component is uniquely determined.

Conversely, each actual step from $q$ to $q'$ with witness $v$ can be followed by line segments. At the state
\[
 S(q)=(1,q,|q|^2,0,0,0,0)
\]
change $\theta$ from zero to one. Join the resulting point to
$(0,0,0,1,v,|v|^2,0)$ by a segment with $\theta=\alpha$, then join that point to $S(q')$ with $\theta=0$. All equations hold along both segments by homogeneity and incidence. Thus a finite polygon in this set can join $S(q_*(n))$ to a point with $U_h\ne0$ exactly when the machine reaches $h$.

\emph{The two velocities.}
Write $X_*=S(q_*(n))$. The horizontal coordinates are $x=(a,b,w,X)$. Put
\[
 P_1=\sum_{E\in\mathcal E} E(a,X)^2
           + |X-aX_*|^2(b-a^2)^2,\qquad
 P_2=a^4 U_h^2+w^8 .
\]
All coefficients are integer polynomials in $n$. In the first velocity the last term permits $b$ to vary freely on the initial line $X=aX_*$. Away from this line it imposes the parabola $b=a^2$. The equations in $\mathcal E$ hold on the entire initial line.

Bounded speed gives $x=O(\lambda)$ and hence $y_2=O(\lambda^7)$. To attain order seven by a smooth endpoint, choose any configuration $q_h$ at the halt label. Increase $a$ linearly from zero to $\lambda$ and return, taking $X=aS(q_h)$, $b=a^2$ and $w=0$. Each half lasts $C\lambda$ for a sufficiently large constant $C$. The first velocity vanishes and the second is $a^6$. Integration in normalized time gives a polynomial translated endpoint. If the machine reaches $h$, an order-seven word is available as well. First move along $X=aX_*$ with $b=w=0$ to $a=\lambda$, then raise $b$ to $\lambda^2$. With $a,b$ fixed follow the computation polygon multiplied by $\lambda$ in the $X$ variables, hold at the final state, and reverse the entire path to zero. Every segment, including the hold, can be assigned duration $C\lambda$, enlarging $C$ to accommodate the finitely many displacements. All velocities of the horizontal motion are then constant on their segments and polynomial in $\lambda$. The first output remains zero and the hold contributes $C\lambda^7$ to the second output. In all cases a returning $w$-tent of height $\lambda$ alone gives an order-nine word. Constant changes of parameter normalize the positive coefficients.

\emph{Necessity for a bounded number of segments.}
Suppose an order-seven point variation uses a bounded number of segments, allowing arbitrary parameter dependence of the data. Then $y_1=o(\lambda^7)$. Pass to a sequence along which the segment count is fixed, all durations divided by $\lambda$ converge, and all vertices in $(a,X)$ divided by $\lambda$ converge. Zero limiting durations give zero limiting displacements in these coordinates. On a segment with positive limiting normalized duration, use affine time $t\in[0,1]$ and write
\[
 A_\lambda=a/\lambda,\qquad Z_\lambda=X/\lambda,\qquad B_\lambda=b/\lambda^2 .
\]
The first two functions converge uniformly to affine functions $A,Z$. For $E\in\mathcal E$ of degree $d$ the contribution of $E^2$ is the segment duration times $\lambda^{2d}\int_0^1 E(A_\lambda,Z_\lambda)^2\,dt$. Since $2d+1\le7$, we get $E(A,Z)=0$ on the segment. The last term of $P_1$ gives
\[
 \int_0^1|Z_\lambda-A_\lambda X_*|^2
             (B_\lambda-A_\lambda^2)^2\,dt=o(1).
\]
If $Z-AX_*$ is not identically zero, it is bounded away from zero on some closed subinterval of positive length. There $B_\lambda$ converges in $L^2$ to $A^2$. The space of affine functions on that subinterval is closed in $L^2$, so $A^2$ is affine and $A$ is constant on the entire segment. This argument needs no preliminary bound on $B_\lambda$.

After deletion of the segments of vanishing normalized duration, consecutive segments still meet in the limit. We have obtained a limiting polygon from zero in which each segment lies on $Z=AX_*$ or has constant $A$. Positivity of the order-seven coefficient requires $A^4(Z_{U_h})^2>0$ at some point, since $w^8$ contributes only $O(\lambda^9)$. That point lies off the initial line. Trace backwards to the last visit to the initial line. Over this part $A$ is a fixed nonzero constant. Dividing $Z$ by it gives a polygon in the zero set at $a=1$ from $X_*$ to a point with nonzero halt coordinate. This component contains no isolated invalid label. Hence a nonzero halt coordinate identifies a valid halt label, and the machine reaches $h$.

\emph{Exclusion of order eight.}
Suppose the machine does not halt. If a smooth word gave order eight, then $y_1=O(\lambda^9)$. The same limiting construction applies. The product $A^2Z_{U_h}$ must vanish everywhere on the limiting polygon by the preceding component argument. The vertices of a smooth word have Taylor expansions in integer powers of $\lambda$. Hence on each segment, including one with zero limiting normalized duration, the scaled coordinates $(A_\lambda,Z_\lambda)$ differ from their limits by $O(\lambda)$ uniformly in affine time. Thus $a^2U_h=O(\lambda^4)$ everywhere and $y_2=O(\lambda^9)$, a contradiction. The minimum is therefore seven for the halting inputs and nine for the others.
\end{proof}

\subsection{The minimum number of segments}
\begin{corollary}[Exact word length]\label{cor:machine-length}
If the machine in Theorem~\ref{th:counter-words} reaches $h$ after $\ell$ instructions on input $n$, the least uniform number of affine segments for order seven is $6\ell+2$, both for point variations and for smooth finite words. If the control value on each segment must be independent of $\lambda$, the exact count is $6\ell+4$. Both counts exclude the initial reference interval. No total computable function of $n$ bounds either count on the inputs admitting order seven.
\end{corollary}
\begin{proof}
Combine the initial motion along $X=aX_*$ with the rise of $b$ in a single segment. This is allowed because $b$ is free on that line. Use the three segments for each step and reverse the entire path immediately, omitting the hold. The final incoming segment already has a positive integral of $a^4U_h^2$. This gives $6\ell+2$ segments with smooth data.

For the converse, consider points of the algebraic set at $a=1$ whose readings lie in the undirected computation component of $q_*(n)$. Write $d(q)$ for the number of steps remaining from $q$ to $h$. This is finite throughout the component and decreases by exactly one on each directed edge. Set $\chi(t)=\min(1,|t|)$. At $\beta=0$ define $\Phi=-3d(q)+\chi(\theta)$. At $\beta\ne0$ put $d=d(v^-)$ and set
\[
 \Phi=
 \begin{cases}
 -3d+2-\chi(\alpha),&\theta=\alpha,\\
 -3d+2+\chi(\alpha),&\theta=0 .
 \end{cases}
\]
The formulas agree when $\alpha=0$. On a segment with $\beta$ identically zero the state is fixed. Otherwise the transition is fixed wherever $\beta\ne0$ and one of $\theta=\alpha$, $\theta=0$ holds identically on the segment by the polynomial identity $\beta\theta(\alpha-\theta)=0$. At an isolated zero of $\beta$ the corresponding formula agrees with the state formula, since $\alpha=1$ there and $d(v^+)=d-1$. Thus the oscillation of $\Phi$ on any one segment is at most one. At $X_*$ its value is $-3\ell$. At a point with $U_h\ne0$ its value is strictly greater than $-1$, since any incident transition there must end at $h$ and $\alpha\ne0$.

The limiting polygon in the necessity proof closes at zero since its physical horizontal endpoint is $o(\lambda^7)$. Some vertex off the initial line has $A\ne0$ and nonzero halt coordinate, by affinity of the latter on each segment where $A$ is a nonzero constant. Between the last visit to the initial line before this vertex and the first visit after it, $A$ is constant and nonzero. Divide $Z$ by $A$ as above. The oscillation bound forces at least $3\ell$ segments on each side of the vertex. Before and after this part the polygon must also change $A$ from and back to zero, requiring at least two further segments. This proves the lower bound.

For amplitudes independent of $\lambda$, split each of the two outer motions into one motion along the initial line with $b=0$ and one pure $b$ motion of duration $C\lambda^2$. This gives $6\ell+4$ segments. For the reverse bound, take the first and last segments of positive limiting normalized duration on the indicated portion off the initial line. On each, $B_\lambda\to A^2$ in $L^2$ on a nontrivial subinterval. Since these functions are affine and $A$ is constant, convergence is uniform on the whole segment. In particular, at the beginning of the first such segment and the end of the last we have $a=\lambda A+o(\lambda)$ and $b=\lambda^2 A^2+o(\lambda^2)$, $A\ne0$. A single displacement in a fixed direction from zero cannot have these two asymptotics. The same applies to the final return up to $o(\lambda^7)$. Thus at least two additional segments are needed on each side, even if the limiting excursion starts or ends in the interior of a counted segment. Any total computable upper bound would decide arrival at $h$ by simulating the machine for that many steps.
\end{proof}

\begin{corollary}[Dependence on a bound for the number of segments]\label{cor:word-count}
For the family in Theorem~\ref{th:counter-words} there is no total computable function of the input bounding the number of segments needed whenever order seven is attainable by a smooth finite word. One may choose the set of inputs admitting such a word to be complete among computably enumerable sets under many-one reductions.
\end{corollary}
\begin{proof}
For the vertical target in Theorem~\ref{th:counter-words}, at any fixed segment count and order, replace the durations and controls by their Taylor polynomials through that order. For a polynomial integrator the displacement and integrated vertical velocity on each segment are polynomial in its duration, its control and its initial state. Thus the required coefficients are unchanged. Duration polynomials have zero constant term and are either zero or have positive first nonzero coefficient. Conversely such polynomials give valid durations for small positive parameter and bounded controls. A fixed time dilation and constant rescaling of the parameter enforce admissibility and the required leading coefficient. The coefficient and sign conditions are first-order over the reals. Only the active segments need be included, since an initial wait at the origin has no effect. A total computable bound would therefore decide the problem. Enumeration over the segment count gives semidecidability, and the fixed machine may simulate a partial recursive function with a many-one complete domain.
\end{proof}

\subsection{Undecidability with a fixed polynomial map}
\begin{corollary}[A single polynomial map]\label{cor:fixed-word-map}
There is a fixed polynomial integrator with three nonnegative vertical velocities of degree at most eight and integer coefficients for which the least smooth finite word order is undecidable as a function of the target. For zero horizontal component and vertical targets
\[
 z_n=\bigl(1,(1+n)^2,n^2\bigr),\qquad n\in\mathbb N ,
\]
the least point and smooth endpoint orders are always seven, and the least smooth finite word order is seven or nine.
\end{corollary}
\begin{proof}
Add to the machine in Theorem~\ref{th:counter-words} a register $k$ initialized to $n$ and left unchanged by every step. Use the enlarged configurations $q_*(n)$ and equations $\mathcal E$, including the new register in both ends of each transition. Thus the value of register $k$ is constant on every computation component. Write $U_k$ for its coordinate. To allow all initial inputs in one system put
\[
 D(a,X)=\bigl(\alpha-a,\ \beta,\ V,\ M,\ \theta,\
 U-aq_*(0)-U_k(q_*(1)-q_*(0))\bigr).
\]
At $a\ne0$, the equations $\mathcal E=0$ and $D=0$ give exactly $X=aS(q_*(c))$ for some real $c$, where $q_*(c)$ denotes the affine extension of the input configuration and $c=U_k/a$. Indeed $\alpha L=|U|^2$ determines the remaining coordinate.

Add a horizontal coordinate $w'$ and define
\begin{align*}
 F&=\sum_{E\in\mathcal E} E(a,X)^2+|D(a,X)|^2(b-a^2)^2,\\
 R_1&=F+a^2\alpha^2U_h^2+w^8,\\
 R_2&=a^2(\alpha+U_k)^2U_h^2+w^6(w+w')^2,\\
 R_3&=F+a^2U_k^2U_h^2+w^6(w')^2 .
\end{align*}
Use $R_1,R_2,R_3$ as the vertical velocities. The combination
\[
 (1+n)R_3-nR_2+n(1+n)R_1
   =(1+n)^2F+a^2 U_h^2(U_k-n\alpha)^2+w^6(w'-nw)^2
\]
has zero target coefficient. In any point variation of order $s$ along $z_n$, therefore, $\int F=o(\lambda^s)$. Since $\int(R_1-F)=O(\lambda^7)$ by bounded speed and the first target component is one, $s\ge7$.

In the limiting polygon constructed as in Theorem~\ref{th:counter-words} write $\bar\alpha,\bar U$ for the corresponding entries of $Z$. For order seven or eight the same argument applies with $D(A,Z)$ in place of $Z-AX_*$. The integral of the displayed nonnegative combination is $o(\lambda^7)$, so on every segment of positive limiting duration
\[
 E(A,Z)=0\quad(E\in\mathcal E),\qquad
 A^2\bar U_h^2(\bar U_k-n\bar\alpha)^2=0 .
\]
Segments of zero limiting duration collapse to points. Whenever $A$ changes on a segment, the affine approximation argument for $b/\lambda^2$ forces $D(A,Z)=0$ there.

If $A\bar\alpha\bar U_h\ne0$ at some point, consider the last segment changing $A$ before that point. Such a segment exists since $A$ starts at zero, and the point cannot lie on it because the initial label is different from $h$. From the end of that segment to the point, $A$ is a fixed nonzero constant. Dividing $Z$ by $A$ gives a computation polygon starting at $S(q_*(c))$ for some $c$. At the chosen point the decoded configuration has register $\bar U_k/\bar\alpha=n$, so $c=n$ by preservation of the register. Its label is valid because its component contains a valid initial configuration. Since $\bar U_h\ne0$, it is the halt label. The machine therefore reaches $h$ on input $n$.

For a nonhalting input this proves that $A\bar\alpha\bar U_h$ vanishes throughout the polygon. This precludes order seven because the only possible leading contribution to $\int R_1$ is then zero. At order eight for a smooth word the zero target coefficient of the combination gives $\int F=O(\lambda^9)$. The uniform Taylor estimate for the scaled vertices gives $a\alpha U_h=O(\lambda^4)$ along every segment. Hence $\int R_1=O(\lambda^9)$, again a contradiction.

For all inputs the curved excursion at the halt label, with register $k$ equal to $n$ and $w=w'=0$, gives $F=0$ and vertical velocity $a^6z_n$. For a halting input use the word following the computation and returning along its reverse. On this path $F=0$ and $U_k=n\alpha$ throughout, so the velocity is $a^2\alpha^2 U_h^2 z_n$ with positive integral at order seven. Finally a returning $w$-tent of height $\lambda$ with $w'=nw$ and all other coordinates zero gives velocity $w^8z_n$, attaining order nine. For each fixed $n$ a common constant time dilation ensures the speed bound and a constant rescaling of $\lambda$ normalizes the coefficient.
\end{proof}

It follows that for this fixed system the set of vertical targets attainable at order seven by smooth finite words is not semialgebraic, even allowing arbitrary real coefficients in its description. Otherwise its inverse image under $t\mapsto (1,(1+t)^2,t^2)$ would be a finite union of intervals and points. Its intersection with the nonnegative integers would be finite or cofinite, contrary to undecidability.

\end{document}